\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=16.3cm,textheight=23.4cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\title[Sharp Constants in the Carbery--Wright Inequality]{Sharp Constants in the Carbery--Wright Inequality}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Sharp Constants in the Carbery–Wright Inequality},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For the Carbery--Wright polynomial sublevel inequality \(\Pr(\|P\|\le u)\le C(u/\|P\|_r)^{1/k}\), we determine the sharp constants for degrees \(k\ge2\), \(r>0\), over finite-dimensional log-concave probabilities, namely \(C=2^{2-1/k}\Gamma(kr+1)^{1/(kr)}\); the affine case \(k=1\) was established by He. For normalized volumes of convex bodies in fixed dimension \(n\) we obtain \(2^{2-1/k}m_{kr}^{1/(kr)}\) for \(k\ge2\) and \(\max(1,2m_r^{1/r})\) for \(k=1\), where \(m_h=n^h\Gamma(h+1)\Gamma(n+1)/\Gamma(n+h+1)\); the same formulas apply to scalar and Banach-valued polynomials within these classes.
\end{abstract}
\maketitle

\section{Introduction}
Carbery and Wright \cite[Theorem 8]{CW} related the size of a polynomial sublevel set to an integral norm with constants independent of the ambient dimension, including norm-valued polynomials. Our starting point is the sharp Chebyshev tail comparison of Nazarov, Sodin and Volberg \cite{NSV} in the formulation of Fradelizi \cite[Corollary 4]{F}, which already treats Banach-valued polynomials and the fixed-dimensional convex-volume class. The equality examples for this tail comparison are also prior: Ganzburg \cite[Theorems~2.1 and 2.2, Remark~2.4]{Ganzburg} explicitly treats the exponential-density product model, the convex-cone volume model, and the corresponding finite-rank Banach-valued tail comparisons. The scalar extremizers have the form \(P(x)=\tau T_k(2x_1/d-1)\). Their tails at levels \(\tau\) and \(\tau T_k(a)\) are, in the exponential model, \(e^{-d}\) and \(e^{-(1+a)d/2}\), respectively. On the normalized convex-cone model the corresponding layer measures are powers of the remaining relative height; on the simplex they are exactly the beta-model survival functions used below. Taking \(d\downarrow0\) in these established Chebyshev examples supplies the moment-normalized lower witnesses, as detailed in the scalar sharpness section. Our contribution is the optimization over all thresholds in the integrated moment comparison, including the constant-polynomial branch for the fixed-dimensional affine case, not a new tail inequality or a new Chebyshev extremizer construction. For degree one, He \cite[Theorem 1, equation (2)]{He} already determined the exact norm small-ball constant at every positive moment order for finite-dimensional real normed spaces with log-concave laws. Indeed if $P(x)=Ax+b$ is a Banach-valued affine polynomial on a finite-dimensional real domain, its range lies in the finite-dimensional real subspace $E=\operatorname{span}_{\mathbb R}(\operatorname{Ran}A,b)$. The pushforward $\lambda=P_\#\mu$ is log-concave on its affine support, and
\[
 \int_E\|y\|^r\,d\lambda(y)=\int\|P(x)\|^r\,d\mu(x),\qquad
 \lambda\{\|y\|\le u\}=\mu\{\|P\|\le u\}.
\]
Hence He's theorem gives exactly $2\Gamma(1+r)^{1/r}$, with the same shifted-exponential sharpness example. We retain an independent proof at this endpoint to handle the distinct fixed-dimensional convex-body moment and the transition where constant polynomials are extremal. The higher-degree exact coefficient and the fixed-dimensional beta-moment improvement are not consequences of He's norm theorem.

Let $W$ be exponential with mean one, or, for a positive integer $n$, let $W$ have survival function $(1-w/n)_+^n$ for $w\ge0$. The latter is the law of $n x_1$ on the standard simplex in $\R^n$ with normalized volume. Use the exponential law for the class of all log-concave probabilities and the second law for normalized volumes of convex bodies in fixed dimension $n$. Write $m_h=\E W^h$.
\begin{theorem}
Let $k\ge1$ be an integer, $r>0$, $h=kr$. In either class the least uniform constant in
\[
 \mu\{\|P\|\le u\}\le C_{k,r}(u/N_r)^{1/k},\qquad
 N_r=(\int\|P\|^r\,d\mu)^{1/r}>0,\quad u>0,
\]
for polynomials of degree at most $k$ is
\[
 C_{k,r}=\begin{cases}
 2^{2-1/k}m_h^{1/h}&k\ge2,\\
 \max(1,2m_r^{1/r})&k=1.
 \end{cases}
\]
The same constants apply to real scalars and to norms of Banach-valued polynomials on real domains.
\end{theorem}
\subsection*{Evaluation of the model moments}
On the standard simplex, the region $x_1>w/n$ is a translate of the simplex scaled by $1-w/n$ for $0\le w\le n$. Indeed subtract $w/n$ from the first coordinate and divide each coordinate by $1-w/n$. The volume ratio is $(1-w/n)^n$. Differentiating the survival function shows that the density of $W$ is $(1-w/n)^{n-1}$ on $(0,n)$. Substituting $v=w/n$ gives
\[
\begin{aligned}
 m_h &= n^{h+1}\int_0^1 v^h(1-v)^{n-1}\,dv\\
 &= n^{h+1}\frac{\Gamma(1+h)\Gamma(n)}{\Gamma(1+n+h)}
 = n^h\frac{\Gamma(1+h)\Gamma(1+n)}{\Gamma(1+n+h)} .
\end{aligned}
\]
For the exponential model integration of $w^h e^{-w}$ gives $\Gamma(1+h)$. The same notation for both laws is convenient because the quantity to be optimized is a normalized moment. More precisely, for $p=\Pr(Z\le u)$ and $Z=\|P\|$,
\[
 \big[p(N_r/u)^{1/k}\big]^{kr}=p^{kr}\E(Z/u)^r .
\]
All quantities are nonnegative. Thus an upper bound $B$ on the right yields the constant $B^{1/(kr)}$, with no use of a triangle inequality for the $r$th moment.

For the exponential law Jensen's inequality gives $m_r^{1/r}\ge\exp(\E\log W)=e^{-\gamma}>1/2$, where $\gamma$ is Euler's constant. Hence for $k=1$ in the log-concave class the maximum is $2\Gamma(1+r)^{1/r}$, in agreement with the formula in the abstract. For the uniform interval ($n=1$), however, $m_r^{1/r}=(1+r)^{-1/r}\to e^{-1}<1/2$ as $r\downarrow0$. Constant polynomials then give the larger term in the maximum. Thus at $r=1$ the log-concave coefficient is $2^{2-1/k}(k!)^{1/k}\sim4k/e$.

\section{A common distributional bound}
For the two model laws set $\theta=0$ and $\theta=1/n$, respectively. Their survival functions and densities can be written uniformly as
\[
 S_\theta(w)=\begin{cases}e^{-w},&\theta=0,\\
 (1-\theta w)_+^{1/\theta},&0<\theta\le1,\end{cases}
 \quad
 f_\theta(w)=\begin{cases}e^{-w},&\theta=0,\\
 (1-\theta w)^{1/\theta-1},&0<\theta\le1,\end{cases}
\]
where the latter formula is taken on the positive interior of the support and zero outside it. In particular $f_\theta(0+)=1$ and $f_\theta$ is nonincreasing. In the normalized volume case, Brunn--Minkowski gives for measurable sets $A,B$ in the convex body and $0<\lambda<1$ the inequality
\[
 \mu((1-\lambda)A+\lambda B)^{1/n}
 \ge(1-\lambda)\mu(A)^{1/n}+\lambda\mu(B)^{1/n}.
\]
Thus this is the $\theta=1/n$ case of the distribution theorem of Fradelizi; log-concavity gives its $\theta=0$ case.

\begin{lemma}[Common tail envelope]\label{common-envelope}
Write $Z=\|P\|$, $p=\Pr(Z\le u)\in(0,1)$ and choose $t$ with $\Pr(W\le t)=p$. Let $T_k(\cos x)=\cos(kx)$. Then $Z/u$ is stochastically dominated by
\[
 F_t(W)=\begin{cases}1&W\le t,\\T_k(2W/t-1)&W>t.\end{cases}
\]
\end{lemma}
\begin{proof}
The only external distributional input is the sharp polynomial-dilation bound: Corollary 4 of \cite{F} gives, for $a\ge1$,
$\Pr(Z>uT_k(a))\le\Pr(W>(1+a)t/2)$.
For clarity, use the tail transform
\[
 L_\theta(v)=
 \begin{cases}(1-v^\theta)/\theta,&\theta>0,\\
 -\log v,&\theta=0.
 \end{cases}
\]
Here $\theta=1/n$ for normalized volume on a convex body by Brunn--Minkowski, and $\theta=0$ for log-concave measures. For $0<v\le1$ this is decreasing. The survival function $S_\theta$ of the model is its inverse on the positive range, continued by zero beyond $1/\theta$ when $\theta>0$. In particular $L_\theta(1-p)=t$. The comparison in \cite[Corollary~4]{F} bounds the transformed upper tail at $uT_k(a)$ from below by $(1+a)t/2$. To spell out this inversion, if $S=1-p>0$ and $s=(1+a)/2\ge1$, the bound is
\[
 \Pr(Z>uT_k(a))\le
 \begin{cases}
 S^s=e^{-st},&\theta=0,\\
 (1-s+s S^\theta)_+^{1/\theta}=(1-\theta st)_+^{1/\theta},&\theta>0.
 \end{cases}
\]
For the finite-support law the expression is zero whenever $st\ge1/\theta$, because the comparison bounds the tail's transform below by its maximum possible value. Thus in both cases this is exactly $S_\theta(st)$. If the comparison is written with non-strict superlevels, apply it first at $u+\epsilon$ and let $\epsilon\downarrow0$. The increasing union of the resulting events is the strict superlevel at $u$.

For a polynomial of lower degree $j$, $T_j(a)\le T_k(a)$ for $a\ge1$ by $T_j(\cosh v)=\cosh(jv)$. To see the full stochastic ordering, take any threshold $b\ge1$ and solve $T_k(a)=b$ with $a\ge1$. Then
\[
 \{F_t(W)>b\}=\{2W/t-1>a\}
 =\{W>(1+a)t/2\}.
\]
This includes $b=1$, where the constant portion of the envelope has to be excluded. For $0\le b<1$ the comparison is automatic because $F_t\ge1$. Finally $|T_k(x)|\le1$ for $-1\le x\le1$. Hence the $\ell^\infty_2$ norm of $(1,T_k(2W/t-1))$ equals the envelope on both pieces of its definition.
\end{proof}

The stochastic ordering is applicable to the entire moment, rather than separate incompatible tail extremizers. Indeed by Tonelli, for every $r>0$ and every nonnegative $X$,
\[
 \E X^r=\E\int_0^X r s^{r-1}ds
 =\int_0^\infty r s^{r-1}\Pr(X>s)ds.
\]
The integrand has nonnegative weight for the whole range $r>0$. With Lemma \ref{common-envelope} this gives
\[
 \left[p(N_r/u)^{1/k}\right]^{kr}
 =p^{kr}\E(Z/u)^r
 \le p^{kr}\E F_t(W)^r .
\]
We now estimate this last moment simultaneously over every $0<p<1$.

\section{Higher degrees}
Put $A=2^{(2k-1)r}$. Since $3\log 2>2$ and $2\log2>1$, we have $(2k-1)\log2\ge k$ for every $k\ge2$. Applying $e^x\ge1+x$ gives
\[
 A=e^{(2k-1)r\log2}\ge1+(2k-1)r\log2\ge1+kr=1+h\qquad(r>0).
\]
Let $Q(v)$ denote the quantile of $W$, $0<v<1$. In fact
\[
 Q(v)=\begin{cases}-\log(1-v),&\theta=0,\\
 \dfrac{1-(1-v)^\theta}{\theta},&\theta>0.
 \end{cases}
\]
Since $v=\int_0^{Q(v)} f_\theta(w)dw\le Q(v)$, $t=Q(p)\ge p$. Moreover the increasing change of variable $v=1-S_\theta(w)$ on the interior of the support has derivative $f_\theta(w)$, so
\[
 \int_0^t w^h f_\theta(w)dw=\int_0^p Q(v)^h dv
 \ge\int_0^p v^h dv=\frac{p^{h+1}}{h+1}.
\]
For $a\ge1$ expand the half-sum of $(a\pm\sqrt{a^2-1})^k$. Only even powers survive, whence
\[
 T_k(a)=\sum_{2j\le k}\binom{k}{2j} a^{k-2j}(a^2-1)^j
 \le a^k\sum_{2j\le k}\binom{k}{2j}=2^{k-1}a^k.
\]
Above $t$ this gives $F_t(W)^r\le A(W/t)^h$, whereas below $t$ the envelope equals one. Integrating the stochastic comparison is legitimate for every $r>0$ by the identity $\E X^r=\int_0^\infty r v^{r-1}\Pr(X>v)\,dv$ for $X\ge0$. Consequently
\[
 \begin{aligned}
 p^h\E(Z/u)^r&\le p^{h+1}+A(p/t)^h\E[W^h;W>t]\\
 &\le A m_h+p^{h+1}(1-A/(h+1))\le A m_h.
 \end{aligned}
\]
The second line follows by writing the tail moment as a difference:
\[
 (p/t)^h\E[W^h;W>t]
 \le \E[W^h;W>t]
 =m_h-\E[W^h;W\le t]\le m_h-\frac{p^{h+1}}{h+1}.
\]
The discarded term has the required sign since $A\ge h+1$. Taking the $h$th root gives $A^{1/h}m_h^{1/h}=2^{2-1/k}m_h^{1/h}$.

If $p=1$, use $N_r\le u$. The quantile computation with $p\uparrow1$ gives $m_h\ge\int_0^1v^h dv=1/(1+h)$, and hence $A m_h\ge1$. If $p=0$ the left side of the desired inequality vanishes. This proves the upper bound for every $k\ge2$ and $r>0$ without any convexity restriction on the moment exponent.

\section{Affine polynomials and small moments}
For $k=1$ the preceding coefficient comparison can fail: for $0<r<1$ strict convexity of $2^r$ between $0$ and $1$ gives $2^r<1+r$. A different argument is needed for these moments.

\begin{proposition}\label{affine-max}
For $0\le\theta\le1$, $r>0$ and $0<t<1/\theta$ (with upper endpoint $+\infty$ for $\theta=0$), put $p=1-S_\theta(t)$, $F_t(w)=1$ for $w\le t$ and $F_t(w)=2w/t-1$ otherwise. Then
\[
 \sup_t M(t)=\max\{1,2^r m_r\},\qquad M(t)=\E[(pF_t(W))^r].
\]
\end{proposition}
\begin{proof} Set
\[
 b=1/t-\theta,\qquad c=(1-p)/p,\qquad D=b-c,\qquad U=1+2bW.
\]
For $y\ge0$ the conditional survival probability at $t+(1-\theta t)y$ is
\[
 \frac{S_\theta(t+(1-\theta t)y)}{S_\theta(t)}
 = S_\theta(y).
\]
For $\theta>0$ this follows by factoring $1-\theta t$ from the positive part. At $\theta=0$ it follows from the exponential law. Thus the conditional law of $W$ above $t$ is that of $t+(1-\theta t)W$, and the corresponding affine value $2W/t-1$ has law $U$. Differentiating $p=1-S_\theta(t)$ gives $p'=(1-p)/(1-\theta t)$. Since the density decreases,
\[
 p=\int_0^t f_\theta(w)dw\ge t f_\theta(t)=tp',\qquad
 \frac p{tp'}=\frac{p(1-\theta t)}{t(1-p)}=\frac bc\ge1.
\]
In particular $b\ge c>0$ and $D\ge0$. Differentiating the two integrals at $t$ gives
\[
 \frac{M'(t)}{r p^{r}p'}=1-b\E U^{r-1}-D\E U^r .
\]
For the differentiation write $d\mu$ for the law of $W$ and $V_t(w)=2w/t-1$. Then
\[
 M(t)=p^r\left(p+\int_t^\infty V_t(w)^r\,d\mu(w)\right).
\]
The lower-limit term cancels $p'$ because $V_t(t)=1$. Since $\partial_t V_t=-(V_t+1)/t$, the conditional law above $t$ gives
\[
 \frac{M'}{rp^rp'}=1+c\E U^r
 -\frac{1-p}{tp'}\E[U^{r-1}(U+1)].
\]
Here $(1-p)/(tp')=(1-\theta t)/t=b$. For clarity, expanding the derivative explicitly,
\[
\begin{aligned}
 M'&=r p^{r-1}p'\left(p+(1-p)\E U^r\right)
       -\frac{r p^r}{t}(1-p)\E[U^{r-1}(U+1)],\\
 \frac{M'}{r p^r p'}&=1+c\E U^r-b\E U^r-b\E U^{r-1}
 =1-D\E U^r-b\E U^{r-1}.
\end{aligned}
\]
Collecting the two coefficients proves the displayed derivative formula. On compact interior intervals $V_t\ge1$ in the tail integral, so differentiation is dominated by $C(1+w^r)$ even when $r<1$.

Both subtracted terms increase with $b$. For the first, the derivative of $b(1+2bw)^{r-1}$ is $(1+2bw)^{r-2}(1+2rbw)>0$. For the second, put $S=1-p$ and $x=-\log S$. Then
\[
 \frac{dc}{db}=\frac{S}{b(b+\theta)(1-S)^2},\qquad
 \left(\frac{dc}{db}\right)^{-1}=
 \frac{\theta^2\sinh^2(x/2)}{\sinh^2(\theta x/2)}\ge1,
\]
as follows. Since $t=1/(b+\theta)$,
\[
 \frac{dS}{db}=\frac{S}{(1-\theta t)(b+\theta)^2}
 =\frac{S}{b(b+\theta)},\qquad
 \frac{dc}{dS}=\frac1{(1-S)^2}.
\]
For $\theta>0$, $S^\theta=b/(b+\theta)=e^{-\theta x}$ implies $b=\theta/(e^{\theta x}-1)$. Hence
\[
 b(b+\theta)=\frac{\theta^2}{4\sinh^2(\theta x/2)},\qquad
 \frac{(1-S)^2}{S}=4\sinh^2(x/2).
\]
Convexity and $\sinh(0)=0$ give $\sinh(\theta x/2)\le\theta\sinh(x/2)$ for $0<\theta\le1$. At $\theta=0$, $S=e^{-1/b}$ so $b=1/x$ and the ratio is $(2\sinh(x/2)/x)^2\ge1$ by $\sinh y=\int_0^y\cosh s\,ds\ge y$. Thus $dc/db\le1$, and $D'=1-c'\ge0$. Also for $b_2\ge b_1$, the inequality $(1+2b_2 W)^r\ge(1+2b_1 W)^r$ holds pointwise. Multiplying by the nonnegative, nondecreasing $D$ gives
\[
 D(b_2)\E(1+2b_2W)^r\ge D(b_1)\E(1+2b_1W)^r .
\]
The first term of $G(b):=b\E U^{r-1}+D\E U^r$ is strictly increasing by its pointwise derivative calculated above. Thus $G$ is increasing in $b$. Since $db/dt=-1/t^2<0$, $1-G(b(t))$ is nondecreasing in $t$. The strictly positive factor $r p^r p'$ in the derivative formula shows that $M$ is first nonincreasing, then nondecreasing, with either interval possibly empty. Its supremum on the open interval is therefore bounded by the maximum of its two endpoint limits. At the lower endpoint $p/t\to1$, and at the upper endpoint $p\to1$. Thus $pF_t(W)$ tends almost surely to $2W$ as $t\downarrow0$ and to one as $t\uparrow1/\theta$ (to infinity in the parameter $t$ when $\theta=0$). Since $t=Q(p)\ge p$ as in Section~3, the integrable function $(1+2W)^r$ dominates $(pF_t(W))^r$. Dominated convergence gives the endpoint moments $2^rm_r$ and $1$, respectively. This proves Proposition \ref{affine-max}.
\end{proof}
By Lemma \ref{common-envelope}, $(pN_r/u)^r\le M(t)$ for every $0<p<1$. Taking $r$th roots of the proposition proves the claimed upper constant $\max(1,2m_r^{1/r})$. For $p=1$ the bound $N_r\le u$ gives $pN_r/u\le1$, and for $p=0$ the ratio is zero.

\section{Scalar sharpness}
Use the established Chebyshev equality examples of Ganzburg \cite[Theorems~2.1 and 2.2]{Ganzburg}: set $P_t(W)=T_k(2W/t-1)$ at level one. Its sublevel probability is $\Pr(W\le t)\sim t$ as $t\downarrow0$. Write $T_k(x)=\sum_{j=0}^k c_jx^j$. The recurrence $T_{j+1}=2xT_j-T_{j-1}$ gives $c_k=2^{k-1}$. Thus
\[
 t^kP_t(W)=\sum_{j=0}^k c_j t^{k-j}(2W-t)^j
 \longrightarrow 2^{2k-1}W^k .
\]
For $0<t\le1$ the absolute value is bounded by $C_k(1+W^k)$. Both laws have finite moment of order $kr$, so dominated convergence applies after taking $r$th powers. With $N_r(t)$ the norm of this test, the actual ratio at level one tends to
\[
 \frac{\Pr(W\le t)}{t}
 \left(\E |t^kP_t(W)|^r\right)^{1/(kr)}
 \longrightarrow 2^{2-1/k}m_h^{1/h}.
\]

To verify the lower bound one in the affine case, choose any nonzero constant scalar polynomial $P(x)=a$ and $u=|a|$. Then $N_r=|a|$, $p=\mu\{|P|\le u\}=1$, so the ratio $pN_r/u=1$ exactly. Taken together with the scalar Chebyshev witness, this realizes the maximum of the two endpoint bounds. The model exponential measure is log-concave because its density is log-affine on the convex half-line; in the fixed-dimensional volume class the scalar witnesses are realized on the simplex. Therefore the sharp lower bound applies to both the scalar and Banach-valued classes.  In the simplex case the test is a polynomial of the first coordinate of a full-dimensional body, so no dimension limit is needed. \hfill$\square$

\Needspace{4\baselineskip}
\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The mathematical proofs in this manuscript are presented independently of the extent of the corresponding formalization.

\section*{AI assistance and author responsibility}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision, and \LaTeX{} typesetting. In particular, Codex assisted with the tail-to-moment comparison and the affine extremal calculation. OpenAI ChatGPT assisted with the present revision and typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{CW} A. Carbery and J. Wright, \emph{Distributional and $L^q$ norm inequalities for polynomials over convex bodies in $\R^n$}, Math. Res. Lett. \textbf{8} (2001), 233--248.
\bibitem{F} M. Fradelizi, \href{https://arxiv.org/abs/0807.0080}{\emph{Concentration inequalities for $s$-concave measures of dilations of Borel sets and applications}}, Electron. J. Probab. \textbf{14} (2009), no.~71, 2068--2090.
\bibitem{Ganzburg} M. I. Ganzburg, \emph{Polynomial inequalities on sets with \(k_m\)-concave weighted measures}, J. Analyse Math. \textbf{135} (2018), 389--411. \href{https://doi.org/10.1007/s11854-018-0044-9}{doi:10.1007/s11854-018-0044-9}, Theorems~2.1--2.2 and Remark~2.4.
\bibitem{He} Z. He, \href{https://worldresearchstate.com/research/papers/WRS-P010682/v/1/paper.pdf}{\emph{Sharp norm small-ball constants at every moment order}}, WRS-P010682-v1, December 20, 2026.
\bibitem{NSV} F. Nazarov, M. Sodin and A. Volberg, \href{https://arxiv.org/abs/math/0108212}{\emph{The geometric Kannan--Lov\'asz--Simonovits lemma, dimension-free estimates for volumes of sublevel sets of polynomials, and distribution of zeroes of random analytic functions}}, St. Petersburg Math. J. \textbf{14} (2003), 351--366.
\end{thebibliography}
\end{document}